\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{thm}{Theorem}
\newcommand{\Q}{\mathbb Q}

\begin{document}
\noindent QSPACE-DUALITY-P2 \hfill v1, 31 December 2026
\par\medskip\hrule\bigskip
{\LARGE\bfseries Stability radii for two-point schedules\\[4pt] with unrestricted row slopes\par}
\medskip
\noindent Atsuo Sadahiro
\paragraph{Abstract.}
How large can the algebraic degree of an intercept tolerance be when one two-point schedule must remain uniquely optimal at every mean? For rational data, strict support and nonvanishing mixed blocks, we obtain the maximum $2^n(3d+2)$ when the rational slopes are unrestricted across instances and fixed during perturbation. Here $n$ counts blocks and $d$ counts distinct varying squared-length profiles up to scale on the most diverse edge. Three rows suffice. For one edge, the rank of the rational square classes of the scales gives a sharper law. We give two counts of the stationary degree and show how to retain it at a real minimum. Two certificates identify the primitive degree-544 polynomial in a five-profile example.
\section{Problem and reduction}
For a finite list of at least two rows with strictly increasing labels $x_i$, intercepts $\beta_i$, slopes $s_i$, row vectors $v_{ik}$ and nonnegative affine weights $w_k(q)$ on $[0,1]$, maximize
\[
 \frac{T(p)}{\sqrt{1+S^2}},\quad
 T(p)=\beta^\top p-\sum_{k=1}^n w_k(q)\|V_k\|_2,\quad
 V_k=\sum_i p_i v_{ik},\quad S=s^\top p
\]
over $p\ge0$ with $\mathbf1^\top p=1$ and a prescribed value of $x^\top p$. All row data and weight coefficients are rational. Write $T=T_q$ when $q$ needs emphasis. An increasing chain of row indices from the first to the last prescribes linear interpolation $p=(1-t)e_a+t e_b$ on successive edges. Assume all $V_k$ are nonzero there, including endpoints, and $\tau=\min_i\min_{q\in\{0,1\}} T_q(e_i)>0$ (all rows, both weight endpoints).

For an entrant $j\notin\{a,b\}$ set $\theta=(x_j-x_a)/(x_b-x_a)$ and $c=(1-\theta)e_a+\theta e_b-e_j$. This includes extrapolation. Set $H=1+S^2$, $\delta=c^\top s$, $W_k=\sum_i c_i v_{ik}$ and
\[
 \eta=Hc-\delta S p,\quad
 g=H c^\top\beta-\delta S\beta^\top p+
 \sum_k w_k(q)\frac{\delta S\|V_k\|^2-H\langle V_k,W_k\rangle}{\|V_k\|}.
\]
Assume strict support $g>0$ throughout for $q=0,1$. By the uniform radius theorem of [1], the largest open intercept box radius preserving unique optimality at every mean and $q$, capped at $\tau$, is
\[
 R=\min\{\tau,\ \min_{(a,b),j}\min_{t\in[0,1],\,q\in\{0,1\}} g/\|\eta\|_1\},
\]
where the ratios range over chain edges and entrants, with empty minimum $+\infty$. The shift $\beta\mapsto\beta+z$ adds $\eta^\top z$ to $g$ and $\eta_j=-H$.
\newpage
\subsection*{What is being counted?}
Wendell [3] studies simultaneous coefficient tolerances in linear programming. Here a single intercept box must preserve the prescribed optimizer for a continuum of means. The projection of a mixed block depends on the mean, and the normalization also changes the sensitivity vector. The minimum is taken over both the mean and the potential entering row.

Nie and Ranestad [4] relate generic optimization degree to complex critical points. Rostalski and Sturmfels [5, Eq.~(3.2)] discuss an equation for an optimal value using projective duality. Nie, Parrilo and Sturmfels [6, Eq.~(5)] use a product over radical signs in the study of the $k$-ellipse. We use this last elimination method on a derivative. A count of signed critical points bounds the degree here, but equal critical values or a minimizing endpoint can lower the actual degree.

For slopes affine in the labels, $\delta=0$ for every test, so $H$ cancels. The maximum in [1] is $2^n\max\{1,3d-2\}$. We allow fixed arbitrary rational slopes and prove sharpness for the real minimum after imposing positivity. The arithmetic refinement in Section 5 distinguishes a repeated squared norm from a repeated norm carrying a new independent square root. Appendices G--I give two certificates for one rational instance.

\subsection*{Proof of the radius reduction}
For completeness, write $\nu(r)=\sqrt{1+(s^\top r)^2}$, $F(r)=T(r)/\nu(r)$ and let $p$ be the prescribed mixture. Since $T$ is concave and $\nu$ convex, for $F(p)>0$ the function $T-F(p)\nu$ is concave and vanishes at $p$. Its gradient $h$ there satisfies $c_j^\top h=g_j/H$, where subscripts index entrants. The two linear constraints give $p-r=\sum_{j\ne a,b}r_j c_j$. Hence
\[
 \nu(r)(F(r)-F(p))\le h^\top(r-p)
   =-\sum_{j\ne a,b}r_j g_j/H .
\]
Strict positivity of the gaps implies uniqueness since only $p$ uses the two prescribed rows alone. Concavity gives $T(p)\ge\tau$ before perturbation. The argument applies after any intercept shift of sup norm below $\tau$ that preserves strict gaps. At fixed $p$ each gap is affine in $q$, so both endpoint tests suffice.

The infimum of $\eta^\top z$ over the open box of radius $r_0$ is $-r_0\|\eta\|_1$. If the least ratio is below $\tau$, choose a shift with norm strictly between that ratio and any larger proposed radius at most $\tau$, taking signs opposite to $\eta$. A minimizing gap becomes negative. By continuity this happens at an interior mean even if the original test was at an endpoint. There the feasible direction $-c_j$ has positive directional derivative of $F$. This proves the open-box claim without any assertion about ties on its boundary.
\newpage
\section{Degree bound}
Let $d$ be the maximum over edges of the number of distinct squared norms up to positive proportionality, counting only blocks whose direction varies.
\begin{thm}
Among all rational instances and prescribed chains satisfying Section 1 with fixed $n\ge1$ and $0\le d\le n$, the maximum of $[\Q(R):\Q]$ is
\[
                         2^n(3d+2).
\]
Three rows with unit weights and planar blocks suffice.
\end{thm}
\subsection*{Where can the minimum occur?}
Fix an edge, entrant and weight endpoint. The support numerator $g$ is analytic on a neighborhood of the closed edge, by nonvanishing. The denominator $D=\|\eta\|_1$ is positive because $\eta_j=-H$. Its only potential interior corners come from the signs of polynomials of degree at most two.

\paragraph{Lemma (interior sign changes).}
If a coordinate of $\eta$ changes sign at $t_0\in(0,1)$, then $g/D$ cannot have a local minimum there.
\begin{proof}
Let $I$ index the coordinates that change sign at $t_0$. Each has a simple zero. Identically zero coordinates and double zeros make no derivative jump. Consequently
\[
 D'_+(t_0)-D'_-(t_0)=2\sum_{i\in I}|\eta_i'(t_0)|>0.
\]
Continuity and strict support imply
\[
 (g/D)'_+(t_0)-(g/D)'_-(t_0)
 =-\frac{2g(t_0)}{D(t_0)^2}\sum_{i\in I}|\eta_i'(t_0)|<0 .
\]
At a local minimum the left derivative would be nonpositive and the right derivative nonnegative. This is impossible.
\end{proof}
Thus it suffices to partition at actual sign changes. If a constant cell supplies a global minimum, continuity makes its endpoints minimizers as well. The lemma forces these to be the original edge endpoints. For a nonconstant cell an interior minimum is stationary. The inner minimum over all tests is attained, when nonempty, by compactness and finiteness. An active test must itself attain its minimum at that point.

\paragraph{A sign change with rational inputs.}
Use labels $(0,1,2)$, the outer edge, a single constant unit block of weight one, intercepts $(11,2,11)$ and slopes $(0,-3/5,2)$. The effective intercepts are $(10,1,10)$. Here $\delta=8/5$ and
\begin{align*}
 \eta_0&=1/2-16t/5+26t^2/5,\qquad \eta_2=1/2-6t^2/5,\\
 g&=9(1+4t^2)-32t .
\end{align*}
Both $\eta_0$ and $g$ have negative discriminants and positive leading coefficients. The switch at $t=\sqrt{5/12}$ is genuine. The lemma excludes it from the minimum even though the switching coordinate is irrational. This example also illustrates why the strict inequality for $g$ is used in the proof.
\newpage
\subsection*{Upper bound for Theorem 1}
Split at the interior sign changes in the lemma. On each cell $D=\|\eta\|_1$ is polynomial of degree at most two and positive on its closure. With $e$ varying profiles on the edge, write
\[
 f=g/D=(N+\sum_{i=1}^e M_i/y_i)/D,\quad y_i^2=Q_i(t).
\]
Here the $Q_i$ are pairwise nonproportional positive irreducible quadratics over $\Q$ (the two affine vector coefficients are linearly independent). The coefficients of $N,M_i$ lie in a real field $L$ obtained by adjoining at most $n-e$ square roots of positive rationals, one per repeated profile or fixed direction. Indeed a fixed direction comes from a rational vector times an affine scalar of constant sign. Thus $\deg N\le2$, $\deg M_i\le3$. At the original endpoints only $e$ more square roots of rational numbers are needed. Hence these endpoint values have degree at most $2^n$. The same holds for the cap, since its value is one row residual at a weight endpoint.

Write $J(P)=P'D-PD'$. Clearing the derivative yields
\[
 D^2 f'=J(N)+\sum_i K_i/y_i^3,\qquad
 K_i=Q_i J(M_i)-Q_i'M_iD/2.
\]
We have $\deg J(N)\le2$, $\deg K_i\le5$ by cancellation at degree six. Multiply by $\prod_i y_i^3$ and take the product over all sign choices. This lies in $L[t]$ and has degree at most $2^e(3e+2)$ by growth at infinity. It vanishes identically only for a constant function, since disjoint simple roots give independent square classes even over algebraically closed constants. Indeed each signed expression is a field conjugate, so a zero product forces $f^\prime=0$. The lemma handles constant cells.

At an interior critical coordinate $\alpha$ the number of distinct conjugate tuples $(\alpha,y_1,\ldots,y_e)$ over $L$ is bounded by that product degree. At each conjugate coordinate all roots are nonzero and each distinct tuple supplies a distinct sign index with a vanishing local analytic factor, hence at least one unit of multiplicity. Equal factors are counted with repetition. The value belongs to the tuple field. Multiplying by $[L:\Q]\le2^{n-e}$ gives the assertion, including the empty product case.
\newpage
\section{Attainment with a nonconstant mixed slope}
Use labels $0,1,2$, the outer edge and unit weights. Put $u=t-1/2$, $S=u$, $\delta=h>0$ rational and small, so the middle slope is $-h$. Take outer intercept interpolation $B+Cu$ and middle intercept $B-A$. Both outer coordinates of $\eta$ are at least $H/2-h|u|>0$ for $0<h<1/2$, hence
\[
 H=1+u^2,\quad D=2H-hu,\quad N=AH-hu(B+Cu).
\]
For $d>0$ use $V_i=(r_i,u)$, $r_i=i+1$, $Q_i=r_i^2+u^2$, and $W_i=(a_i/r_i,b_i)$, so $M_i=huQ_i-H(a_i+b_i u)$. In each of the $n-d$ extra blocks take constant $V=\epsilon(1,l_j)$ and $W=c_j(1,l_j)$, with small positive rational $\epsilon$. Set $\lambda_j=\sqrt{1+l_j^2}$, choosing positive integers $l_j$ successively divisible by all preceding radicands. These nonsquare pairwise coprime radicands give degree $2^{n-d}$ for $L=\Q(\lambda_j:j)$. Add $\sum_j\lambda_j(hu\epsilon-Hc_j)$ to $N$. Each middle vector is the outer average minus $W$.

\paragraph{Generic stationary equation.}
Treat $A,B,C,a_i,b_i,c_j$ as independent parameters over $\Q$. Let $K$ be $L$ with all parameters except $B$ adjoined, and take $u$ transcendental over $K$. In $T=K(u,y_1,\ldots,y_d)$ solve $f'=0$ for $B$ using its coefficient $2h(u^2-1)$ in $J(N)$. Denote the solution by $B_*$. The branch-root calculation below shows each $K_i$ is nonzero. The stabilizer is trivial since the $K_i/y_i^3$ have distinct independent sign characters. Thus $T=K(u,B_*)$.

Use the sign product of Section 2 with $B$ replaced by $Z$. It is irreducible up to units over $K(u)$ as a polynomial in $Z$, by the orbit calculation. Its leading coefficient in $Z$ is, up to sign,
\[
 [2h(u^2-1)]^{2^d}\prod_i y_i^{3\cdot2^d}.
\]
At a root of $Q_i$ only the $i$th summand survives after clearing radicals, and $Q_i'M_iD$ is nonzero there: $H=1-r_i^2\ne0$, the coefficient of $a_i$ in $M_i$ is $-H$, and $D$ has nonzero real part. At $u=\pm1$ the coefficient of $C$ in each cleared factor is nonzero since $J(-hu^2)=-hu(4-hu)$. Thus there is no content in $K[u]$. Each factor has full order $3d+2$ at infinity by the coefficient of $Z$. Gauss's lemma now gives irreducibility over $K(Z)$ in $u$ and $B_*$ is transcendental over $K$ (otherwise the primitive product would divide a polynomial in $Z$ alone). Consequently
\[
 [T:K(B_*)]=2^d(3d+2).
\]
\newpage
\subsection*{A second count using the covering curve}
Here is a geometric check of both degree counts. Work over algebraically closed constants of characteristic zero. For a cell in Section 2, take the smooth projective curve $X$ of the field generated by the $y_i$ over the coordinate line. Write $m=2^e$. Over each of the $2e$ simple roots of the $Q_i$ there are $m/2$ points of index two, since exactly one radical ramifies there. There is no ramification at infinity since each quadratic has even degree and nonzero leading coefficient. With empty branch set when $e=0$, Riemann--Hurwitz [7] gives
\[
 2g_X-2=-2m+em=m(e-2).
\]
Let $k=\deg D$. The poles of $f$ are bounded by the pullback of the zeros of $D$, plus one at every radical branch point on $X$, plus at most $2-k$ at each point above infinity. The last bound follows from $M_i/y_i=O(t^2)$ there. Adding the bounds also permits collisions of zeros of $D$ with branch values. Thus for nonconstant $f$,
\[
 \deg(f:X\to\mathbb P^1)\le km+em+(2-k)m=m(e+2).
\]
A second application of Riemann--Hurwitz bounds total ramification by $m(3e+2)$. Each conjugate of a regular interior stationary tuple is a ramification point because the edge coordinate is a local parameter there. This recovers the upper bound over the coefficient field before adjoining its constant factors over $\Q$.

When $\delta=0$ we may first cancel $H$. Then $N,D$ are constant, each $M_i$ is at most linear and no pole occurs at infinity. For $e>0$ the pole degree is at most $em$, yielding $m(3e-2)$ by the same argument. The extra allowance of $2m$ in pole degree thus explains the $4m$ change in the ramification bound. For $e=0$ the cancelled function is constant.

\paragraph{Why the full count occurs in Section 3.}
On the generic curve with $e=d$, the map $B_*$ is obtained by dividing the negative of the $B$-free part of $D^2f'$ by $2h(u^2-1)$. At each radical branch point it has a pole of order three, since $K_i$ is nonzero at the corresponding root. At each point above $u=\pm1$ it has a simple pole by the nonzero coefficient of $C$. At infinity the numerator grows at most quadratically and the denominator has degree two. These are all the poles. Their total degree is
\[
 3dm+2m=m(3d+2).
\]
The degree of the pole divisor equals the function-field degree [7]. Base change preserves the degree of this finite map of geometrically integral curves. This checks the generic count without polynomial content calculations. Section 4 is still needed to recover the critical value field and select the real minimum.
\newpage
\section{Recovering the value field and the real branch}
Identify $B=B_*$ and let $F$ be the rational function field over $\Q$ in all parameters including $B$. Write $v=f(u)$ at this generic stationary point. Parameter derivations extend uniquely through finite separable extensions. For the monic minimal polynomial $p_v$ over $F$, $\partial v=-(\partial p_v)(v)/p_v^\prime(v)\in F(v)$, where $\partial p_v$ differentiates coefficients only. The term from motion of $u$ vanishes by stationarity, including the induced motion of $y_i$ since $2y_i\partial y_i=Q_i^\prime\partial u$. Hence
\[
 u=\frac{\partial_C v}{\partial_B v},\qquad
 \partial_{a_i}v=-\frac{H}{Dy_i},\qquad
 \partial_{c_j}v=-\frac{H\lambda_j}{D}.
\]
Since $\partial_B v=-hu/D\ne0$ in the function field, these identities recover $u$, each $y_i$ and each $\lambda_j$. Thus $F(v)=T$. Since the parameters are algebraically independent over $L$, $[K(B_*):F]=[L:\Q]=2^{n-d}$. The tower law gives degree $2^n(3d+2)$, including $d=0$.

For $d>0$ start at $h=0$, $A=4$, $C=b_i=c_j=0$, $a_i=1/d$, and $B$ sufficiently large that $\tau>4$. Then $f=(4-\sum_i 1/(d y_i))/2$ is positive, below 2 and strictly convex with opposite derivative signs at the ends, since $r_i^2>2u^2$. These strict conditions persist for fixed sufficiently small rational $h>0$ and an open parameter box.

For $d=0$ take $A=1,B=6,C=-10,c_j=0$, and $\epsilon\sum_j\lambda_j<1/4$. Then $\tau>3/4$ and
\[
 f=1/2-hu(k-10u)/D,\qquad k=11/2-\epsilon\sum_j\lambda_j .
\]
For small $h>0$ this lies strictly between 0 and $3/4$. Its derivative is negative at zero and positive at $1/2$ since $J(u(k-10u))=2k(1-u^2)-10u(4-hu)$. On the negative half $f\ge1/2$. Thus the minimum is interior, with strict separation from both endpoints persisting in a real box.

\paragraph{Keeping the degree on the real branch.} Apply Hilbert irreducibility with weak approximation [2] to the monic minimal polynomial of $v$ over $F$, excluding coefficient poles. By [2, Proposition 3.3.5] the exceptional set is thin after excluding the discriminant locus. By [2, Theorem 3.5.3], taking the real place in the excluded set, finitely many finite places admit a product of local open sets avoiding it. Weak approximation on affine space meets these conditions together with the real box. The identity $p_v(f(u))=0$ holds at every real stationary solution there. Indeed substitute $B_*$, clear denominators and reduce modulo $y_i^2-Q_i$. All squarefree coefficients vanish identically by independence, and $D,y_i,2h(u^2-1)$ do not vanish on the interval. Thus the actual uncapped minimum satisfies the specialized irreducible polynomial and is below the cap. This completes the argument.
\newpage
\section{A sharper law for one prescribed edge}
On a single edge with $d$ profiles choose one actual squared norm $Q_i$ per varying class. Record every remaining varying squared norm as $aQ_i$ and every fixed-direction squared norm as $a\,l(t)^2$ with rational affine $l$ and positive rational $a$. Let $\rho$ be the rank of these $a$ modulo rational squares, i.e. the dimension of their span in $\Q_{>0}^{\times}/(\Q_{>0}^{\times})^2$ over the two-element field. Changing the representative divides the ratios by one of them and preserves their span. Changing $l$ multiplies $a$ by a square. Write $R_g$ for the minimum of the gap ratios before truncation, assuming at least one entrant.
\begin{thm}
Under Section 1 with a single edge, at least one entrant and fixed $n,d,\rho$ with $0\le\rho\le n-d$, the sharp maxima are
\[
 \max\deg_{\Q} R_g=2^{d+\rho}(3d+2)=:m,\qquad
 \max\deg_{\Q} R=\max\{m,2^n\}.
\]
Each maximum is attainable with three rows, possibly by different data. For $d>0$ every block may be required to rotate.
\end{thm}
\begin{proof}
The constant field generated by the recorded square roots has degree $2^\rho$. Indeed, adjoining an independent class doubles the degree: if its square root were present it would be an eigenvector for all previous sign changes, hence a rational multiple of one squarefree monomial. Section 2 now bounds an interior stationary minimum on a nonconstant cell by $m$ and original endpoints by $2^{d+\rho}$. The cap contributes at most $2^n$.

For the lower bound in Sections 3--4 use independent $\lambda_j$ only for the first $\rho$ extra blocks and set the remaining $l_j=0$, $\lambda_j=1$. This replaces $[L:\Q]$ by $2^\rho$ and leaves the stationary equation argument unchanged. For $d>0$ we can also make all extras rotate. Put
\[
 T_j=\begin{pmatrix}1&-l_j\\l_j&1\end{pmatrix},\qquad
 V_{d+j}=\epsilon T_j V_1,\qquad
 W_{d+j}=T_j(c_j/r_1,0)^\top .
\]
Here vectors are columns. Each extra contributes $\lambda_j(hu\epsilon Q_1-Hc_j)$ to $M_1$ instead of contributing to $N$. Its squared norm is $\epsilon^2\lambda_j^2 Q_1$. The coefficient of $a_1$ remains unchanged, so the branch-root test, stabilizer and primitivity argument still apply. Now $\partial_{c_j}v/\partial_{a_1}v=\lambda_j$ recovers the constants. At $h=0,c_j=0$ the same strict convexity holds. Choose $B$ after the block vectors to keep the cap slack. Thus $m$ is attained below the cap.

\newpage
To realize the cap degree independently, keep the prescribed outer vectors and choose new middle vectors $(1,k_i)$ with pairwise coprime nonsquare $1+k_i^2$ as in Section 3. Set all slopes to zero. Choose a rational middle intercept just above the sum of their lengths, giving a residual in $(0,1)$. Independent sign changes give $2^n$ distinct conjugates of that residual. Taking both outer intercepts equal and sufficiently large forces the outer residuals and every gap ratio above 1, since the projected costs are bounded independently of those intercepts. This proves the second maximum.
\end{proof}
\paragraph{Why truncation matters.}
Take $n=2$, outer vectors $(1,0)$ in both blocks at both ends, middle vectors $(1,1),(1,2)$, intercepts $(20,4,20)$ and zero slopes. Then $d=\rho=0$, $R_g=8$, and $R=4-\sqrt2-\sqrt5$ has degree four, above the gap maximum of two. Indeed the two chord differences are perpendicular to the outer directions. Thus the arithmetic of the middle row can affect the answer even with constant outer profiles.

\paragraph{Multiple edges.}
For a longer chain the proof gives the upper bound
\[
 \deg_\Q R\le\max\left\{2^n,\ \max_E 2^{d_E+\rho_E}(3d_E+2)\right\}
\]
where the two counts must be taken on the same edge $E$. This is an upper bound only for a prescribed list of edge types with shared rows.

\paragraph{Two-block comparison.}
The following table lists maxima, with the last column pointing to an explicit instance when available. The rows with one profile differ only in the arithmetic of the relative scale.
\begin{center}
\begin{tabular}{ccrrl}
\hline
$d$ & $\rho$ & Gap & Capped & Example for capped value\\
\hline
0 & 0 & 2 & 4 & Section 5\\
0 & 1 & 4 & 4 & Appendix C\\
0 & 2 & 8 & 8 & Appendix C\\
1 & 0 & 10 & 10 & Appendix D\\
1 & 1 & 20 & 20 & Appendix D\\
2 & 0 & 32 & 32 & Appendix B\\
\hline
\end{tabular}
\end{center}
\newpage
\section*{Scope and computational evidence}
The unrestricted degree formula concerns a maximum over rational instances. It does not predict the degree of every instance. The single-edge refinement retains the arithmetic of the relative block scales. The cap can depend on row vectors away from the prescribed edge. Neither theorem addresses perturbations of slopes, vanishing mixed blocks, or sharpness for every prescribed list of adjacent edge types.

The accompanying computational appendices give explicit instances. For $n=d$, the following table compares the unrestricted result to the affine-slope maximum in [1].
\begin{center}
\begin{tabular}{rrrr}
\hline
$n=d$ & Affine slopes & Unrestricted & Certificate\\
\hline
1 & 2 & 10 & A\\
2 & 16 & 32 & B\\
3 & 56 & 88 & E\\
4 & 160 & 224 & F\\
5 & 416 & 544 & G--I\\
\hline
\end{tabular}
\end{center}
For the last instance the minimum lies strictly between
$1.274900406184153775558834$ and that number plus $10^{-24}$.
Appendices G and H recover the value by differentiating a product over signs and certify the coefficients by modular characteristic polynomials. Appendix I uses a product of conjugates and a resultant divisibility argument. These explicit computations are separate from the existence proof.
\section*{References}
\begin{enumerate}
\item A. Sadahiro, \emph{Sharp algebraic degree of uniform stability radii for two-point schedules}, Hexagon 2612.13236v1 (2026), Sections 3--7.
\item J.-P. Serre, \emph{Topics in Galois Theory}, 2nd ed., Sections 3.3--3.5, 2007.
\item R. E. Wendell. The tolerance approach to sensitivity analysis in linear programming. \emph{Management Science} 31 (1985), 564--578.
\item J. Nie and K. Ranestad. Algebraic degree of polynomial optimization. \emph{SIAM Journal on Optimization}. doi:10.1137/080716670. arXiv:0802.1233.
\item P. Rostalski and B. Sturmfels. Dualities in convex algebraic geometry. arXiv:1006.4894.
\item J. Nie, P. A. Parrilo and B. Sturmfels. Semidefinite representation of the $k$-ellipse. arXiv:math/0702005.
\item The Stacks Project Authors. \emph{The Stacks Project}, Tags 0AYQ (degrees on curves) and 0C1B (Riemann--Hurwitz).
\end{enumerate}
\clearpage

\noindent QSPACE-DUALITY-P2 \hfill v1 computational appendices, 31 December 2026
\par\medskip\hrule\bigskip
{\Large\bfseries Stability radii for two-point schedules with unrestricted row slopes\par}
\medskip
\noindent Atsuo Sadahiro \hfill Computational appendices A--I
\par\medskip
Numbered sections refer to the main paper. Here $u=t-1/2$, $H=1+u^2$ and $J(P)=P'D-PD'$. Each instance uses the outer edge on labels $0,1,2$ with unit weights. The reproduction guide follows Appendix I.
\appendix
\section{A degree-ten example with one block}
Take $d=n=1$, $h=1/1000$, $A=4$, $B=10$, $C=b_1=0$, $a_1=1$. The middle vector is $(3/2,0)$, giving $\tau=9/2$. After rescaling write
\[
 Q=4+u^2,\quad D=2000H-u,\quad N=4000H-10u,\quad M=uQ-1000H.
\]
Then $f=(N+M/\sqrt Q)/D$ is positive throughout since $N\ge3995$, $|M|<1253$, $\sqrt Q\ge2$, and $f(0)=7/4$. Put
\[
 L=J(N),\quad K=QJ(M)-uMD,\quad P=L^2Q^3-K^2.
\]
The accompanying exact check finds one root of $P$ in each open half of the interval. Only the positive root is stationary on the desired sheet. Indeed $LQ^{3/2}+K$ changes from negative to positive on the right, whereas $LQ^{3/2}-K$ changes sign on the left. The two cannot vanish together since $L=16000(u^2-1)$ has no zero here. The positive root gives the unique minimum.
At that root $K\ne0$ and $1/\sqrt Q=-LQ/K$. The primitive part in $z$ of
\[
 \operatorname{Res}_u(P,(zD-N)K+MLQ)
\]
is irreducible of degree ten and has exactly one root in $(0,7/4)$. Thus
\[
 u_*\simeq0.04966333098236,\qquad R\simeq1.74992223810648.
\]
\paragraph{Scope.}
The slope data stay fixed under perturbation. The maximum permits nonaffine slopes and does not imply a degree increase for every instance. Vanishing mixed vectors are excluded. The scripts check the explicit examples.
\newpage
\section{Two profiles and a degree-32 radius}
In Section 3 take $n=d=2$, $h=1/1000$, $A=4$, $B=10$, $C=b_i=0$, $a_1=a_2=1$. The middle vectors are $(3/2,0)$ and $(8/3,0)$. Thus $\tau=11/6$, as the outer rows have residuals above 4. Set
\[
 Q_1=4+u^2,\quad Q_2=9+u^2,\quad M_i=uQ_i-1000H,
\quad f=\frac{N+\sum_i M_i/\sqrt{Q_i}}{D}
\]
with $N,D$ as in Appendix A. Since $|M_i|<1255$, $N\ge3995$, and $\sqrt{Q_i}\ge2$, the gap is positive. Moreover $f(0)=19/12<\tau$.
Put $L=J(N)$, $K_i=Q_i J(M_i)-uM_iD$, and define
\[
 U=Q_1^3Q_2^3,\quad X_i=K_i^2 U/Q_i^3,\quad
 P=(L^2U-X_1-X_2)^2-4X_1X_2 .
\]
This clears the product of the four factors $L+\sum_i\sigma_i K_i/Q_i^{3/2}$. Its primitive part is irreducible of degree 32. Exact real isolation finds four simple roots on the edge. In increasing order, the sign pairs are
\[
 (-,+),\quad(-,-),\quad(+,+),\quad(+,-).
\]
The verifier bounds the radicals at both ends of each isolating interval by integer square roots. Each interval has a sign change in the indicated factor. Simplicity precludes a second vanishing factor. Only the third root belongs to the physical branch, with derivative changing from negative to positive.

\paragraph{Recovering the minimum.}
At this root put $x_i=K_i/Q_i^{3/2}$. From $x_1+x_2=-L$ we get
\[
 x_i=(X_{3-i}-X_i-L^2U)/(2LU),\qquad
 v=(N+\textstyle\sum_i M_i Q_i x_i/K_i)/D.
\]
All divisions are valid by coprimality with $P$. Write $v=A_0/B_0$ after reduction modulo $P$. The primitive resultant of $P$ and $zB_0-A_0$ is irreducible of degree 32 and has exactly one root in $(0,19/12)$. The isolating intervals give
\[
 u_*\simeq 0.02105743514072,\qquad R\simeq1.58331533904673.
\]
As a second check, reduce the coefficient vectors of $1,v,\ldots,v^{31}$ in the power basis modulo 1009. The degree of $P$ is preserved and $B_0$ is invertible there. Rank 32 implies independence over $\mathbb Q$ by reduction of the determinant. This test uses no irreducibility assumption on the reduction modulo 1009.
\newpage
\section{A quartic with no rotating directions}
Choose $n=1,d=0$, $h=1/10$, $A=1$, $B=6$, $C=-10$, $\epsilon=1/10$, $l_1=1$ and $c_1=0$. All three block vectors are $(1,1)/10$. We have $\tau=1-\sqrt2/10$ and
\[
 k=11/2-\sqrt2/10,\qquad
 f=1/2-\frac{u(k-10u)}{20(1+u^2)-u}.
\]
The numerator of the subtracted term is at most $k^2/40<0.729$ and its denominator exceeds $19.98$. Thus $f>0.463$. The derivative signs in Section 4 and $f\ge1/2$ on the negative half put the minimum in the interior and below $1/2$. At the minimum the following polynomial in $u$ has a double root:
\[
 (2z-1)(20(1+u^2)-u)+2u(k-10u).
\]
Taking its discriminant and eliminating $k$ with $(10k-55)^2-2$ gives the irreducible primitive quartic
\begin{align*}
 &6392002500z^4-19092060000z^3+20364379900z^2\\
 &\qquad-9121918800z+1459156401.
\end{align*}
Its unique root in $(0.463,0.5)$ gives $R\simeq0.465966256005$. This example isolates the effect of a moving slope even when every block is constant.

\paragraph{Two fixed blocks.}
Keep the same slopes and intercepts, and give every row the two vectors $(1,l_1)/20$ and $(1,l_2)/20$. Use $(l_1,l_2)=(0,1)$ or $(1,2)$. The same formula for $f$ holds with
\[
 k=11/2-(\sqrt{1+l_1^2}+\sqrt{1+l_2^2})/20.
\]
The cap exceeds $3/4$. All conjugates of $k$ lie in $(5,6)$, so each corresponding minimum lies in $(0,1/2)$ by the same derivative argument and the bound $6^2/(40\cdot19.98)<1/2$. Each minimizer has positive coordinate. Increasing $k$ therefore strictly decreases the minimum by testing at the old minimizer. The physical $k$ is the least conjugate.

Eliminating $k$ from the discriminant with its minimal polynomial gives irreducible polynomials of degrees four and eight, respectively. Exact root counts give two and four roots in $(0,1/2)$, respectively, exhausting the distinct minima just described. The largest root in that interval is the physical radius in each case. These inputs realize the two positive ranks of Section 5 with no rotation.
\newpage
\section{Two rotating blocks sharing one profile}
Keep the first block and all scalar data of Appendix A. Apply
$T_l=\left(\begin{smallmatrix}1&-l\\ l&1\end{smallmatrix}\right)$
to each of its three row vectors to obtain a second block. The two squared norms are $Q$ and $(1+l^2)Q$. With $c=1+\sqrt{1+l^2}$, the ratio is
\[
 f=\frac{N+cM/\sqrt Q}{D},\quad
 Q=4+u^2,\quad M=uQ-1000H,\quad H=1+u^2,
\]
where $N=4000H-10u$, $D=2000H-u$. Take $l=1$ or $3/4$. Then $2<c<5/2$, so $\tau=6-3c/2>2$ (the outer residuals exceed 4). The numerator is positive by $N\ge3995$, $|M|<1253$ and $\sqrt Q\ge2$. Also $f(0)=2-c/4<3/2$.

With $L=J(N)$ and $K=QJ(M)-uMD$, the derivative has sign $L+cK/Q^{3/2}$. It is negative at $-1/2$ since both terms are negative, and positive at $1/2$ since $2K>-27L>0$ there and $\sqrt Q<3$. Hence every minimum is interior. Set $A=L^2Q^3$ and $B=K^2$. Clearing $A=c^2B$ gives the rational polynomials
\[
 P_1=(A-3B)^2-8B^2,\qquad P_{3/4}=16A-81B .
\]
At stationarity $K\ne0$ since $L=16000(u^2-1)$ does not vanish. Substituting $c/\sqrt Q=-LQ/K$ gives the same value equation in both cases. The primitive part of
\[
 \operatorname{Res}_u(P_l,(zD-N)K+LQM)
\]
is irreducible and has exactly one root in $(0,3/2)$ in each case. The interval therefore selects the minimum even though the eliminations include other signs.
\begin{center}
\begin{tabular}{cccrr}
\hline
$l$ & Length ratio & $\rho$ & Degree & Radius (rounded)\\
\hline
$1$ & $\sqrt2$ & 1 & 20 & 1.396434806875\\
$3/4$ & $5/4$ & 0 & 10 & 1.437485336143\\
\hline
\end{tabular}
\end{center}
The power ranks modulo 1009 are respectively 20 and 10, using the same method as Appendix B. The two examples differ by a constant rotation and a scale in the second block. The rotation preserves all relevant inner products.
\newpage
\section{An explicit degree-88 radius}
Take labels $(0,1,2)$, intercepts $(16,12,16)$ and slopes $(-1/2,-1/1000,1/2)$. Interpolate rows 0 and 2. For each $r=2,3,4$ use a unit-weight block with row entries
\[
 (r,-1/2),\quad (r-1/r,0),\quad (r,1/2).
\]
The middle residual is $49/12$, while both outer residuals exceed $16-\sum_r(r+1/2)=11/2$. With $u=t-1/2$ put
\[
 H=1+u^2,\quad D=2000H-u,\quad N=4000H-16u,
 \qquad Q_r=r^2+u^2,\quad M_r=uQ_r-1000H .
\]
The ratio $f=(N+\sum_r M_r/\sqrt{Q_r})/D$ has positive numerator since $N\ge3992$, $|M_r|<1259$ and $\sqrt{Q_r}\ge2$. Also $f(0)=35/24<\tau$, so the cap is slack.

\paragraph{Selecting the real minimum.}
Write $J(F)=F'D-FD'$, $L=J(N)=28000(u^2-1)$, $K_r=Q_rJ(M_r)-uDM_r$. Then
\[
 g=D^2 f'=L+\sum_r K_r/Q_r^{3/2},\quad
 g'=56000u+\sum_r (Q_r K_r'-3u K_r)/Q_r^{5/2}.
\]
For each numerator in the sum all even coefficients are nonnegative. Keeping the constant term and subtracting the absolute odd terms evaluated at $1/2$ gives respective lower bounds
\[
 7926625,\qquad 33621375/2,\qquad 24649375.
\]
The first alone exceeds $28000(17/4)^2\cdot3$, so $g'>0$. Rational enclosures of the radicals give $g(-1/2)<0<g(1/2)$. There is a unique minimizing coordinate $u_*$.

\paragraph{Elimination.}
Let $U=\prod_r Q_r^3$, $V_r=U/Q_r^3$, $A=L^2U$, and $(X,Y,Z)=(K_r^2V_r)_{r=2,3,4}$. Define
\[
 b=A+X-Y-Z,\quad c=b^2-4AX-4YZ,\quad
 \Phi=c^2-64AXYZ.
\]
Indeed, pairing $L$ with the first radical and squaring against the remaining pair gives the four expressions $b\pm2\sqrt{AX}\pm2\sqrt{YZ}$, whose product is $\Phi$. Equivalently, $P(u)=\Phi(A,X,Y,Z)$ is $U^4$ times the product of all eight signed forms of $g$. Thus $P(u_*)=0$.
\newpage
\paragraph{Irreducibility and recovery.}
The primitive polynomial $P$ has degree 88. The following computations retain its degree. The determinant column uses rows indexed by powers starting at zero.
\begin{center}
\begin{tabular}{rrrr}
\hline
Prime & Factor degrees of $P$ & Power rank & Determinant\\
\hline
1021 & $1,87$ & 88 & 1002\\
1031 & $7,81$ & 88 & 431\\
\hline
\end{tabular}
\end{center}
No proper positive factor degree is compatible with both rows, proving irreducibility over $\Q$. In particular the root is simple, so exactly one signed factor vanishes. At fixed $u_*$ treat $L,K_r$ temporarily as independent inputs. The partial derivative of the product with respect to $L$ is nonzero. Taking the ratio of its $K_r$ and $L$ derivatives and using the positive physical branch gives
\[
 \frac1{Q_r^{3/2}}=\frac{K_rV_r\Phi_{X_r}}{LU\Phi_A},
 \qquad (X_2,X_3,X_4)=(X,Y,Z).
\]
Here subscripts on $\Phi$ mean formal partial derivatives before substitution. Consequently the radius equals $a(u_*)/b_0(u_*)$, where
\[
 a=NLU\Phi_A+\sum_r M_r Q_r K_r V_r\Phi_{X_r},\qquad
 b_0=DLU\Phi_A .
\]
At each prime $b_0$ is invertible modulo $P$. In the quotient by $P$ the coefficient vectors of $(a/b_0)^j$, $0\le j<88$, in the monomial basis have the ranks shown above. Invertibility and preservation of degree ensure these are reductions of the characteristic-zero computations. Either determinant proves independence over $\Q$. Thus the actual radius has degree 88.

\paragraph{A reproducible interval.}
The primitive part $E$ of $\operatorname{Res}_u(P,zb_0-a)$ is therefore the minimal polynomial up to rational scaling. The script reconstructs it by integer interpolation at $0,\ldots,88$ (degree at most 88) and checks $-1$ separately. Rational bisection and evaluation give
\begin{align*}
 0&<10^{24}u_*-31102443839895831206701<1,\\
 0&<10^{24}R-1458290203903034278576211<1 .
\end{align*}
For the second integer $j$, let $\sum c_i x^i=10^{24\cdot88}E((j+x)/10^{24})$. The endpoint signs are opposite and $|c_1|>\sum_{i\ge2} i|c_i|$, certifying exactly one root on this interval.
\newpage
\section{Four profiles and a degree-224 radius}
Use the outer edge on labels $(0,1,2)$ with intercepts $(22,18,22)$, slopes $(-1/2,-1/1000,1/2)$ and unit weights. For $r=2,3,4,5$ take the row vectors $(r,-1/2),(r-1/r,0),(r,1/2)$. With $u=t-1/2$ use
\[
 H=1+u^2,\quad D=2000H-u,\quad N=4000H-22u,\qquad
 Q_r=r^2+u^2,\quad M_r=uQ_r-1000H.
\]
Then $f=(N+\sum_r M_r/\sqrt{Q_r})/D$. The outer residuals exceed 6 and the middle residual is $317/60$. The numerator is positive because $N\ge3989$, $|M_r|<1263$ and $\sqrt{Q_r}\ge2$. Since $f(0)=163/120$, the cap is slack.

As in Appendix E put $J(F)=F'D-FD'$, $L=J(N)=40000(u^2-1)$, $K_r=Q_rJ(M_r)-uDM_r$ and $g=D^2 f'$. The four lower bounds on $Q_r K_r'-3uK_r$ obtained by dropping nonconstant even terms and bounding odd terms in absolute value are
\[
 7926625,\qquad 33621375/2,\qquad 24649375,\qquad 41591375/2 .
\]
The first exceeds $40000(17/4)^2\cdot3$, so $g'>0$. The endpoint signs are negative and positive, in that order. This identifies a unique interior minimizer without choosing among roots introduced by squaring.

\paragraph{A recursive signed product.}
Put $U=\prod_r Q_r^3$, $V_r=U/Q_r^3$, $X_r=K_r^2V_r$ and $A=L^2U$. Begin with $F_0(s)=s$. For each successive $X_r$ write
\[
 F_j(s+\sqrt{X_r})=a(s)+\sqrt{X_r}\,b(s),\qquad
 F_{j+1}(s)=a(s)^2-X_r b(s)^2
\]
by separating the even and odd powers of the formal radical. This gives the product over all signs by induction. Write $F_4(s)=\Phi(s^2,X_2,\ldots,X_5)$. Substitution of $s=L\sqrt U$ yields $U^8$ times the product of the sixteen signed versions of $g$. The resulting integer polynomial has content $65536$. Denote its primitive part by $P$.

The reductions of $P$ modulo 1021 and 1091 both retain degree 224. Their proper nonempty factor-degree subset sums are $\{22,32,54,170,192,202\}$ and $\{18,206\}$. Their intersection is empty, proving irreducibility over $\Q$.
\newpage
\paragraph{Recovering the value with one derivative.}
At the minimizing root the signed product has a simple zero, so only the physical factor vanishes. Treat $L,K_r$ as independent at fixed $u$. Appendix E's partial derivative argument gives
\[
 \frac{1}{Q_r^{3/2}}=\frac{K_r V_r\Phi_{X_r}}{LU\Phi_A}.
\]
Set $\dot X_r=K_rV_r M_rQ_r$. To compute the numerator it suffices to propagate one derivative $\dot\Phi$ along this vector, holding $A$ fixed. At a recursion step the derivative is $2a\dot a-\dot X_r b^2-2X_r b\dot b$, where the derivatives of $a,b$ include the dependence on the current $X_r$. Thus
\[
 R=\frac{NLU\Phi_A+\dot\Phi}{DLU\Phi_A}\bigg|_{u=u_*}.
\]
Cancel the polynomial gcd of degree eight and denote the reduced numerator and denominator by $a_0,b_0$. Both have degree 216. Neither the cancelled factor nor the denominator vanishes at the root.

\begin{center}
\begin{tabular}{rrrr}
\hline
Prime & Factor degrees of $P$ & Power rank & Determinant\\
\hline
1021 & $22,32,170$ & 224 & 1006\\
1091 & $18,206$ & 224 & 943\\
\hline
\end{tabular}
\end{center}
For each prime the denominator is a unit modulo $P$. The rows in the table refer to the matrix of powers of $a_0/b_0$ from 0 to 223 in ascending monomial coordinates, as in Appendix E. Either nonzero determinant proves that $R$ has degree 224. Separate derivatives for the four radicals give the same numerator and satisfy the squared radical equations and the unsquared stationarity identity in both quotient rings.

\paragraph{Interval and polynomial.}
Bisection using rational enclosures for the positive square roots gives
\begin{align*}
 0&<10^{24}u_*-35637455014467859770638<1,\\
 0&<10^{24}R-1358274088765307701399984<1 .
\end{align*}
The primitive part of $\operatorname{Res}_u(P,zb_0-a_0)$ is the minimal polynomial up to sign by the degree proof. We interpolate at $0,\ldots,224$ and check at 225. The normalized polynomial vanishes at the recovered value modulo both primes. Translation to $[0,1]$ as in Appendix E gives opposite endpoint signs and a derivative of constant strict sign on the displayed radius interval.
\newpage
\section{Five profiles and a degree-544 radius}
For $r=2,\ldots,6$ use the row vectors $(r,-1/2),(r-1/r,0),(r,1/2)$ with unit weights. The labels are $(0,1,2)$, the intercepts $(30,26,30)$ and the slopes $(-1/2,-1/1000,1/2)$. Keep the notation of Appendix F with $N=4000H-30u$ and $L=56000(u^2-1)$. The outer residuals exceed $15/2$, the middle residual equals $149/20$ and $f(0)=51/40$. Since $N\ge3985$, $|M_r|<1269$ and $\sqrt{Q_r}\ge2$, strict support holds and the minimum is below the cap.

\paragraph{The real branch.}
The first four derivative numerator bounds in Appendix F still apply. The fifth bound obtained by the same rule is $-17079375$. After division by $Q_6^{5/2}\ge6^5$ the contribution is greater than $-2300$. The first contribution alone exceeds $58300$ since $7926625>58300(17/4)^2\cdot3$. Thus $g'>0$ even after allowing $-56000$ from $L'$. Rational bounds give $g(-1/2)<0<g(1/2)$. After 110 bisections with positive square roots enclosed using integer arithmetic we obtain
\begin{align*}
 0&<10^{24}u_*-45570302973611714354848<1,\\
 0&<10^{24}R-1274900406184153775558834<1.
\end{align*}

\paragraph{Arithmetic degree.}
Five steps of the recursion give the product over 32 signs. Let $P$ be its primitive part after substitution. As in Appendix F, recover $R=a_0(u_*)/b_0(u_*)$ by the directional derivative. The cancelled gcd has degree ten and both reduced polynomials have degree 534. The following computations preserve the full degree of $P$.
\begin{center}
\begin{tabular}{rrrr}
\hline
Prime & Factor degrees of $P$ & Power rank & Determinant\\
\hline
1033 & $12,14,122,174,222$ & 544 & 672\\
1087 & $7,9,9,28,491$ & 544 & 711\\
\hline
\end{tabular}
\end{center}
The two sets of subset sums intersect only at 0 and 544. A rational factor would retain its degree at both primes by primitivity and preservation of the full degree. Hence $P$ is irreducible and the simple-root argument of Appendix F applies. Both reductions of $b_0$ are units modulo $P$. Either power determinant proves $[\Q(R):\Q]=544$. This argument does not use the expanded value polynomial.

\newpage
\section{Certifying all 545 integer coefficients}
We give the details because verification at a few primes alone would leave the coefficients undetermined. Put $n=544$. Let $E$ denote the primitive minimal polynomial of $R$ with positive leading coefficient $c$, and write $a$ for the absolute leading coefficient of $P$. Pair every conjugate $v_i$ of the radius with its coordinate $\alpha_i$ by the rational formula above. Since the two degrees are equal, each occurs once. Put
\[
 G=D^2\prod_r Q_r,\qquad
 B=(\|D\|_1+\|N\|_1)\prod_r(r+1)
   +\sum_r\|M_r\|_1\prod_{s\ne r}(s+1),
\]
where the norms here sum absolute coefficients. Then $\deg G=14$ and $G$ is coprime to $P$.

\paragraph{A bound using the original radicals.}
For a finite prime $p$ use $|p|_p=p^{-1}$. In an algebraic closure each $v_i$ is represented by the original radical expression with a consistent choice of signs, by extending the embedding of the coordinate field. Multiplication by $D\prod_r\sqrt{Q_r}$ clears the denominators. The cleared numerator and denominator have growth of order at most seven, with integral polynomial inputs. Thus
\[
 |G(\alpha_i)|_p\max(1,|v_i|_p)^2
 \le \max(1,|\alpha_i|_p)^{14}.
\]
By multiplicativity of the polynomial Gauss norm and primitivity,
$\prod_i\max(1,|v_i|_p)=|c|_p^{-1}$, and similarly for $P$. Using $\left|\operatorname{Res}(P,G)\right|_p=|a|_p^{14}\prod_i|G(\alpha_i)|_p$ gives
$|\operatorname{Res}(P,G)|_p\le |c|_p^2$. Consequently $c^2$ divides the nonzero integer resultant.

At the complex place, $|\sqrt{Q_r(\alpha)}|\le(r+1)\max(1,|\alpha|)$, so
\[
 |G(\alpha_i)|^{1/2}(1+|v_i|)\le B\max(1,|\alpha_i|)^7 .
\]
Multiplying, using the divisibility and bounding the Mahler measure of $P$ by its coefficient sum, yields
\[
 \|E\|_\infty\le c\prod_i(1+|v_i|)
 \le B^n\left(a\prod_i\max(1,|\alpha_i|)\right)^7
 \le B^n\|P\|_1^7=:H_* .
\]
The measure bound follows by averaging $\log |P|$ on the unit circle. Here $B=35869428$ and $H_*$ has 24579 bits.
\newpage
\paragraph{Modular characteristic polynomials.}
In the coordinate field multiplication by $v=a_0/b_0$ has characteristic polynomial $E/c$. Reduce the multiplication matrix at primes preserving the degree of $P$ and invertibility of $b_0$. This reduction commutes with formation of the characteristic polynomial. In particular its rational coefficients are integral at each such prime, so primitivity implies $p\nmid c$.

For reproducibility, let $F$ denote the reduced $P$. In the quotient by $F$ the trace of multiplication by $h$ is the coefficient of $x^{-1}$ in $F'(x)h(x)/F(x)$ at infinity. Indeed the logarithmic derivative sums the simple fractions over roots with multiplicity, and triangularizing multiplication by $x$ gives the same trace. Replacing the numerator by its remainder leaves this coefficient unchanged.

The verifier computes $\mathrm{Tr}(v^{24j+i})$ for $0\le i<24$, $0\le j<23$ by pairing the coefficient vector of $v^i$ with the first 544 negative-power coefficients of
\[
 \frac{(F'v^{24j}\bmod F)(x)}{F(x)} .
\]
These coefficients are obtained by reversing the numerator and denominator and using a truncated series inverse. For $p>544$ Newton identities give the reverse characteristic polynomial as
\[
 \exp\left(-\sum_{k=1}^{544}\frac{\mathrm{Tr}(v^k)}{k}t^k\right)
 \pmod {t^{545}} .
\]

\paragraph{Deterministic comparison.}
The supplied candidate $C$ is primitive, has positive leading coefficient $d$, and its largest absolute coefficient has 8447 bits. We compare its monic normalization with the characteristic polynomials at the first 560 primes in descending order below $2^{61}$. All checks pass. Their product $M$ has 34160 bits and satisfies
\[
 M>2\|C\|_\infty H_* .
\]
Every coefficient of $cC-dE$ is divisible by $M$ and has absolute value strictly smaller than $M$. Therefore $C=E$ by primitivity and the sign convention. This comparison certifies the result independently of the rational reconstruction stopping rule. The candidate was reconstructed using modular coefficients, enlarging the common denominator whenever a coefficient required it. Finally, the translated derivative test of Appendix E isolates exactly one root of $E$ in the interval of Appendix G.
\newpage
\section{A second certificate for the five-profile example}
This check starts from the rows of Appendix G. It shares the stored coefficient files, the height estimate of Appendix H and the FLINT arithmetic library with the first computation. It uses neither the directional derivative of the sign product nor the modular characteristic polynomial.

\paragraph{Real minimum.}
Set $y_r=\sqrt{u^2+r^2}$ and $h=u/(1000(1+u^2))$. Evaluate the equivalent expression
\[
 f(u)=\frac{4-\sum_r 1/y_r-h(30-\sum_r y_r)}{2-h}.
\]
On the 256 closed intervals of length $1/256$ partitioning $[-1/2,1/2]$, use ball arithmetic with 200-bit precision. Substitute a ball enclosing the interval plus a formal variable and keep the first three Taylor coefficients. The constant coefficient encloses $f$ and twice the quadratic coefficient encloses $f''$. The checks give $f>1$ and $f''>1/20$ throughout. The endpoint slopes have opposite signs in increasing order. After 130 bisections of the first derivative, evaluation on the enclosing ball reproduces both intervals of Appendix G.

\paragraph{Elimination by conjugation.}
Let $z_i^2=Q_i^3$, $W=\prod_i z_i$ and
\[
 T=LW+\sum_i K_i \prod_{j\ne i} z_j .
\]
Represent polynomials by the 32 squarefree monomials in $z_i$. To eliminate one radical, multiply the current element by its conjugate under that sign change. The eliminated radical no longer occurs. After five steps the product of all conjugates of $T$ is the signed stationary product times $U^{16}$, since the product of the 32 signed copies of $W$ is $U^{16}$. Its primitive part agrees coefficient by coefficient with $P$.

In parallel accumulate $B$, the product of the other 31 conjugates, by multiplying the initial unit by the conjugating factor at every step. Write $B_0$ for its constant coefficient in the squarefree basis and $B_i$ for the coefficient of $z_i$. At the physical root exactly one signed factor of $T$ vanishes by simplicity of $P$. Hence $B$ evaluates to zero at every other sign and is nonzero at the physical sign. Averaging over signs gives $32 B_0=B(z)$ and $32 B_i z_i=B(z)$ on the positive branch. Thus $B_i/B_0=1/z_i$ and
\[
 R=\frac{NB_0+\sum_i M_i Q_i B_i}{DB_0}\bigg|_{u=u_*}.
\]
The numerator and denominator have degree 467 after cancellation. The common factor and the reduced denominator are coprime to $P$. Cross multiplication with the degree-534 representation in Appendix G gives an exact multiple of $P$ with quotient of degree 457.
\newpage
\subsection*{Direct substitution and the integer conclusion}
Let $v$ be the recovered element of $K=\Q[u]/(P)$. The preceding calculation identifies one real embedding of $v$ with $R$. Write $n=544$. Denote by $C$ the supplied primitive degree-$n$ polynomial. Both $P$ and $C$ have the factor degrees listed in Appendix G modulo 1033 and 1087. Thus both are irreducible over $\Q$.

Take the first 560 primes strictly above $2^{60}$, disjoint from the prime set in Appendix H. For every such prime $p$, the degree of $P$ is preserved, the denominator of $v$ is invertible modulo $P$, and direct polynomial composition gives
\[
                        C(v)=0\quad\text{in }\mathbb F_p[u]/(P).
\]
The implementation groups consecutive coefficients into blocks of 24, evaluates each block on the powers $1,v,\ldots,v^{23}$, and combines them by Horner evaluation at $v^{24}$.

\paragraph{Why the congruences suffice.}
Let $F$ be the primitive integer multiple of the characteristic polynomial of multiplication by $v$, with positive leading coefficient $c$. No assumption on the degree of $v$ is needed. Its $n$ roots $v_i$ are indexed by embeddings of $K$, allowing repetitions. The bound in Appendix H applies verbatim to this list, since the proof only uses the paired conjugates of the coordinate and the value. In particular,
\[
 c\prod_i(1+|v_i|)\le H_*.
\]
At each tested prime, the matrix of multiplication by $v$ in the coordinate basis has entries integral at $p$. Indeed the leading coefficient of $P$ is a unit there and the reduced denominator is invertible. The determinant of multiplication by $C(v)$ is therefore divisible by $p^n$ in the local ring, since every matrix entry vanishes modulo $p$. It follows that the integer
\[
 J=\operatorname{Res}(F,C)=c^n\prod_i C(v_i)
\]
is divisible by $M^n$ for the product $M$ of these primes. On the other hand
\[
 |J|\le \left(\|C\|_1 H_*\right)^n<M^n .
\]
The bit lengths of $\|C\|_1 H_*$ and $M$ are respectively 33030 and 33601. Hence $J=0$. Some embedding kills $C(v)$, and by injectivity $C(v)=0$ in $K$. Irreducibility of $C$ proves degree 544 independently of the power-rank computation. Its sign and content fix the primitive normalization.
\newpage
\section*{Reproduction}
Use Python 3 without optimization, SymPy 1.14.0 and python-flint 0.9.0. From the source directory, run \texttt{python anc/run.py}. This checks Appendices A--I against archived logs. For individual commands below, first change into \texttt{anc/}. The checks concern explicit rational inputs. The specialization argument in Sections 3--5 is separate.
\begin{itemize}
\item \texttt{boundary.py} checks the sign change in Section 2, endpoint and constant-cell examples, and three derivative identities used in Sections 3--4.
\item \texttt{check.py} checks Appendix A, including which root belongs to the physical sign.
\item \texttt{two.py} checks Appendix B by root isolation, elimination and a power rank.
\item \texttt{zero.py} and \texttt{fixed.py} check the discriminant eliminations of Appendix C.
\item \texttt{repeated.py} checks the quartic cap of Section 5 and both scales in Appendix D.
\item \texttt{three.py} checks Appendix E. Both integer polynomials appear in \texttt{three.log} with coefficients in ascending order. The two modular computations also verify the recovered radical equations and the value identity.
\item \texttt{four.py} constructs the recursive product and directional derivative for Appendix F. The file \texttt{verify4.py} proves the degree and checks the archived value polynomial modulo both primes and on the reported interval. Coefficients in \texttt{P224.log} and \texttt{E224.log} are in ascending order.
\item \texttt{five.py} and \texttt{verify5.py} check the Appendix G degree and real interval. The two coefficient files \texttt{P544.log} and \texttt{E544.log} are in ascending order. Run \texttt{python certify.py} for the additional 560-prime comparison in Appendix H. It uses \texttt{lift.py}. For a fresh reconstruction run \texttt{python reconstruct.py} and compare its standard output with \texttt{E544.log}.
\item \texttt{realcheck.py} checks the real branch in Appendix I. Run \texttt{python cross.py} for the conjugate product and the separate 560-prime substitution test. The default is six processes. Run \texttt{python bridge.py} for the exact comparison of both representations and the separation of the prime ranges.
\end{itemize}
To recompute the full integer resultant for Appendix F, run \texttt{python run.py --resultant}. This regenerates the value polynomial with \texttt{eliminate.py}, compares it byte for byte with the archive and runs the other checks. The default is six worker processes. Set \texttt{JOBS=1} for serial execution.
\end{document}